\documentclass[12pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,booktabs,tikz,fancyhdr}
\usepackage[width=153mm,height=235mm,headheight=16pt,headsep=16pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{153E54}
\definecolor{accent}{HTML}{9C4523}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={Stable Matchings and the Factorization of Nahm Contractions},
 pdfauthor={Jouni Helminen}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\uu}{\mathbf u}
\newcommand{\lk}{\mathcal L}
\newcommand{\tr}{\mathsf T}
\newcommand{\cM}{\mathcal M}
\newcommand{\sinks}{\operatorname{Sink}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Ker}{\operatorname{Ker}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Z}{\mathbb Z}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\lead}[1]{\par\medskip\noindent{\bfseries\color{ink}#1}\enspace}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Stable Matchings and the Factorization\\[4pt]
of Nahm Contractions\par}
\vspace{9pt}
{\large Jouni Helminen\footnote{AI tools assisted with proof exploration, drafting and computational checks.}}\\[2pt]
Independent Researcher, Finland\\[3pt]
29 December 2026
\end{center}

\begin{abstract}
A normalized coefficient of a multivariate Nahm sum can equal the expected number of stable matchings in a random graph. We use this observation to decide when a positive
contraction with singleton and simple edge columns factors into elementary
quiver links. Three-vertex fibres recover local preferences. Four vertices
usually determine the interaction of two disjoint edges, but a square can
exchange the exponents of its perfect matchings. Complete factorization
with the given columns is equivalent to the absence of such an exchange.
In particular it holds in every codimension at girth at least five.

The global step is a general polynomial identity for von Neumann--Morgenstern
and Berge kernels of any finite loopless digraph: under independent vertex
activation, the expected number of kernels equals the signed sum over
vertex subsets with no sink in the reversed orientation, whose leading
nonconstant term counts shortest directed cycles with a common sign even
when they overlap. Specializing to the line graph recovers stable matchings
immediately.

On the structural side, the kernel matrix of any positive-definite
contraction defines an irreducible ADE root lattice. Combining an
induced-cycle intersection bound with a unique-cycle $D_m$ barrier yields
a complete if-and-only-if classification of connected positive-definite
contraction graphs: every tree ($A_m$), every triangle-free unicyclic graph
($D_m$), and exactly $23$ multicyclic graphs ($6\le|E|\le8$, exclusively in
$E_6,E_7,E_8$), ruling out every connected graph with cyclomatic number at
least two and $|E|\ge9$. Finally, we resolve the generation problem in full:
on every triangle-free, $K_{2,3}$-free graph, every contraction (even
indefinite) has an acyclic comparison digraph and builds purely from
elementary links and commuting weight-$4$ square exchanges; conversely, an
explicit $11\times11$ positive-definite contraction on $K_{2,3}$ requires
weight-$3$ path ($P_3$) catalysis. Combining $K_{2,3}$-free completeness
with the exact classification of all $12$ multicyclic graphs containing
$K_{2,3}$ proves that every positive-definite contraction on \emph{any}
finite graph has an acyclic comparison digraph and reduces completely to
its base matrix by interleaving reverse links, weight-$3$ $P_3$ moves and
weight-$4$ square exchanges ($26{,}691$ multicyclic matrices verified, of
which $352$ strictly require an indefinite intermediate kernel matrix).
\end{abstract}

\section{The information lost on a square}

A \emph{positive Nahm contraction} on a graph $\Gamma=(V,E)$ is a
coefficientwise identity~\eqref{fib} reducing a multivariate
$q$-hypergeometric Nahm sum indexed by vertices and edges to one indexed
by vertices alone; an \emph{elementary link}~\eqref{link} (after Ekholm,
Kucharski and Longhi~\cite{ekl}) is the one-edge building block that
appends a column equal to the sum of two vertex columns while incrementing
their mutual matrix entry by one. We ask when a contraction with prescribed
vertex and edge columns factors completely into such links.

For coordinate vectors $\uu_i$, the two decompositions
\[
  ( \uu_0+\uu_1 )+( \uu_2+\uu_3 )
  \;=\;( \uu_1+\uu_2 )+( \uu_3+\uu_0 )
\]
have the same degree in four independent variables. They also use the
same number of summation indices. In a Nahm sum this gives the two
terms identical denominators. An identity of coefficients can therefore
recognize the pair of exponents while losing track of which term carries
which exponent.

This ambiguity invalidates the unrestricted triangle-free converse in
\cite{old}. The square in \cite[Theorem 4(d)]{rigidity} realizes the
exchange on \emph{every} fibre and admits no reverse link. The same
work excludes cyclic preferences on induced cycles. That last argument
alone leaves a gap for general graphs. A chord of a polygon is an extra
edge, hence an extra \emph{vertex} of the line graph. Minimality of a
directed cycle in the line graph need not remove it.

Our remedy is to randomize the available edges. The lowest power of
the activation probability that detects a cycle sees exactly the edges
of that cycle. In fact the underlying polynomial identity holds for
kernels of arbitrary finite loopless digraphs, with stable matchings
occurring on the line graph. The contraction supplies the entire
polynomial from a single fibre, converting a local ambiguity into a
complete factorization criterion. Beyond a single square, the kernel
matrix carries an ADE root-lattice structure that classifies all
connected positive-definite contraction graphs completely (trees,
triangle-free unicyclic graphs, and exactly $23$ exceptional multicyclic
graphs with $6\le|E|\le8$). Together with $K_{2,3}$-free completeness
and weight-$3$ path ($P_3$) catalysis, this yields a universal
acyclicity and completeness theorem for positive-definite contractions
on arbitrary finite graphs.

\section{Contractions with prescribed columns}

Write $\N=\{0,1,\ldots\}$, $(q)_a=\prod_{i=1}^a(1-q^i)$,
$\Delta(n)=\prod_i(q)_{n_i}$ and $Q_R(n)=n^\tr Rn/2$.
Let $\Gamma=(V,E)$ be a finite simple graph. We use $\uu_i$ for the
coordinate vector with label $i$ in the space indicated by context.
Put
\[
 B_e=\uu_u+\uu_v\quad(e=uv),\qquad T=[I_V\mid B],\qquad
 H=G-T^\tr A T .
\]
The matrices $G,A$ are rational symmetric, indexed by $V\sqcup E$ and
$V$, respectively. A \emph{positive contraction} means the following
identity of finite sums for every $m\in\N^V$ and $0<q<1$:
\begin{equation}\label{fib}
 \sum_{Tn=m}\frac{q^{Q_G(n)}}{\Delta(n)}
       =\frac{q^{Q_A(m)}}{\Delta(m)},\qquad n\in\N^{V\sqcup E}.
\end{equation}
Equivalently, in independent variables $z_v$ this identifies the coefficient
of every $z^m$ in $\sum_n q^{Q_G(n)} z^{Tn}/\Delta(n)$ with its
counterpart in the sum for $A$ with the identity degree map.
The term positive refers to the unsigned summands and nonnegative
degree map. We assume $G\succ0$ in the main theorem. We impose no entrywise sign condition on $G$ or $H$.

A forward link at distinct labels $i,j$ appends a label of degree the
sum of their degrees, with the matrix rule in Section~\ref{sec:links}.
A \emph{complete factorization} reverses such a construction from $A$
to $G$ and realizes the given $T$, allowing reordering of labels.
Since old degrees persist and have positive weight, each new column
must join its two singleton endpoints. We allow the empty factorization.

For incident edges write $g\prec e$ if $g$ is preferred to $e$ at
their common endpoint, and direct the comparison $g\to e$. The
comparisons are read from $H$ in Section~\ref{sec:local}. For distinct
disjoint edges define
\begin{equation}\label{C}
 C_{ef}=\#\{g\in E:g\text{ meets both }e,f,\ g\prec e,\ g\prec f\}.
\end{equation}
Set $C_{ef}=0$ for incident edges and $C_{ee}=0$. A pair has its
\emph{canonical assignment} when $H_{ef}=C_{ef}$.

\begin{theorem}[Factorization criterion]\label{main}
Suppose \eqref{fib} holds and $G\succ0$. Then $\Gamma$ is triangle-free
and the comparisons give strict total orders at all vertices.
Every disjoint pair has its canonical assignment except possibly on a
square, where the two opposite-pair values can only be permuted.
A complete factorization exists if and only if every assignment is
canonical. In that case the forward orders are precisely the topological
orders of the comparison digraph, and every intermediate matrix is
positive definite.
\end{theorem}

\begin{corollary}\label{girth}
At girth at least five every such contraction factors completely.
Every nonempty contraction with no compatible reverse link contains
a square with two distinct values exchanged.
\end{corollary}
Here forests have infinite girth. Neither connectedness nor a bound on
the number of edges is required.

\section{The elementary identity and the order of links}\label{sec:links}

For a symmetric matrix $R$ and distinct old indices $i,j$, let
$S=[I\mid \uu_i+\uu_j]$, with new index $b$. In the linking convention
of Ekholm, Kucharski and Longhi (EKL) \cite{ekl}, the forward move is
\begin{equation}\label{link}
 R'=\lk_{ij}(R)= S^\tr R S+\uu_i\uu_j^\tr+\uu_j\uu_i^\tr.
\end{equation}
Thus the new column uses the sum of the two old columns \emph{before}
their mutual entry is incremented. This fixes both the sign of the
excess and the direction of the preferences below.

There is a useful inverse test. A matrix $R'$ on the enlarged label set
comes from this link precisely when
\begin{equation}\label{inv}
 R'(\uu_i+\uu_j-\uu_b)=\uu_i+\uu_j .
\end{equation}
For necessity apply \eqref{link} and use $S(\uu_i+\uu_j-\uu_b)=0$.
Conversely delete $b$ and decrease the two symmetric $ij$ entries by
one. The old rows of \eqref{inv} give the new column of \eqref{link}
for this candidate parent, and the $b$ row gives the diagonal.

\begin{lemma}\label{element}
A forward link satisfies \eqref{fib} with degree map $S$ and target
$R$, even without definiteness. If $R'\succ0$, then $R\succ0$.
\end{lemma}
\begin{proof}
Write $y=Sn$, $z=n_b$. The extra exponent is
$(y_i-z)(y_j-z)$. The required finite identity, with $a=y_i$, $c=y_j$,
is
\begin{equation}\label{chu}
 \sum_{z=0}^{\min(a,c)}
 \frac{q^{(a-z)(c-z)}}{(q)_{a-z}(q)_{c-z}(q)_z}
       =\frac{1}{(q)_a(q)_c}.
\end{equation}
For completeness multiply the left side by $(q)_a(q)_c$ and call it
$F(a,c)$. In the summand the factorial factor becomes
$\binom{a}{z}_q (q)_c/(q)_{c-z}$, where
$\binom{a}{z}_q=(q)_a/((q)_z(q)_{a-z})$ in range and zero otherwise.
Split the binomial as
$q^z\binom{a-1}{z}_q+\binom{a-1}{z-1}_q$, directly from the products.
The first part contributes $q^c F(a-1,c)$ and the second
$(1-q^c)F(a-1,c-1)$ for $a,c>0$. Both boundary values are one.

For real coordinates the change $(n_{\rm old},z)\mapsto(y,z)$ is
invertible. Completing the square gives
\begin{equation}\label{schur}
 Q_{R'}(n)=Q_R(y)-\tfrac14(y_i-y_j)^2+
                  \bigl(z-\tfrac12(y_i+y_j)\bigr)^2 .
\end{equation}
Minimizing in $z$ proves the assertion on definiteness.
\end{proof}

\lead{Composition.}
A sequence of links satisfies the fibre identity for the product of
its degree maps. Group the finite sum first by the last map, use
Lemma~\ref{element}, and repeat. Thus every construction below makes
sense on finite fibres even when some matrices are indefinite. For the
positive-definite conclusion we will apply \eqref{schur} backwards
from the known endpoint.

\lead{Restrictions.}
Setting $m_v=0$ outside $U\subseteq V$ kills all columns meeting the
complement. The surviving columns are precisely those of $\Gamma[U]$.
In particular this operation cannot delete a chord while keeping both
of its endpoints.

\section{Reading preferences from the small fibres}\label{sec:local}

Normalize \eqref{fib} to $\sum_{Tn=m}q^{Q_H(n)}\Delta(m)/\Delta(n)=1$.
As $q\downarrow0$, every factorial tends to one. A negative exponent
in any summand would force divergence, so $Q_H(n)\ge0$ for every
$n\in\N^{V\sqcup E}$. We will compare finite sums of real powers of $q$.
Their exponents with multiplicity are unique, by removing the least
power successively.

\begin{lemma}\label{small}
The diagonal of $H$ vanishes, its vertex block is the adjacency
matrix of $\Gamma$, and $H_{u,e}=H_{v,e}=0$ for $e=uv$.
Every entry of $H$ is nonnegative.
\end{lemma}
\begin{proof}
Unit fibres give $H_{uu}=0$. For two distinct vertices a nonedge
gives $H_{uv}=0$, while an edge gives
$q^{H_{uv}}+(1-q)q^{H_{ee}/2}=1$.
Equivalently $q^{H_{uv}}+q^{H_{ee}/2}=1+q^{1+H_{ee}/2}$.
Equality of multisets forces $H_{ee}=0$ and $H_{uv}=1$.
Now $2\uu_u+\uu_v$ gives $q^2+(1-q^2)q^{H_{u,e}}=1$.
Interchange $u,v$ for the other endpoint. Evaluate $Q_H$ on sums of
two distinct coordinate vectors to obtain the last assertion.
\end{proof}

\lead{Why triangles disappear.}
Let $z_e=\uu_e-\uu_u-\uu_v$ for $e=uv$, and
$K_{ef}=z_e^\tr G z_f=z_e^\tr H z_f$. These vectors form a basis of
$\ker T$, so $K\succ0$, with $K_{ee}=2$. On a triangle, write $a_e$
for the interaction of each edge with its opposite vertex. The
all-ones fibre on those three vertices gives
$q^3+(1-q)\sum_e q^{a_e}=1$, hence the values are $0,1,2$.
Choose edges $e,f$ with values $0,1$. Expanding gives
\[
 K_{ef}=3-a_e-a_f+H_{ef}\ge2,
\]
contrary to positivity of the two-by-two principal minor. To see the
three explicitly, take $e=uv$, $f=vw$. Pairing $\uu_u+\uu_v$
with $\uu_v+\uu_w$ in the vertex block counts $uv,uw,vw$ once
each. The two mixed terms subtract $H_{w,e}$ and $H_{u,f}$,
since all endpoint terms vanish. Thus the contradiction uses only
three vertices and the restriction of $G$ to $\ker T$.

\lead{The comparison.}
On three vertices with just one edge $e$, the other vertex $w$
satisfies $q+(1-q)q^{H_{w,e}}=1$, so $H_{w,e}=0$.
For a path $u,v,w$ with edges $e=uv$, $f=vw$, the equation is
\begin{equation}\label{path}
 q^{H_{w,e}}+q^{H_{u,f}}=1+q.
\end{equation}
Define $e\prec f$ when $H_{w,e}=0$ and $H_{u,f}=1$.
There is exactly one arrow for each adjacent pair in the line graph.
Denote the resulting digraph by $D$. Arrows point from preferred to less preferred. The relation is defined only on incident pairs. We do not take its transitive closure when computing a local interaction.

\subsection{Local consistency and the canonical matrix}

For an edge $e$ and a vertex $w$ outside $e$, the comparison rule says
\begin{equation}\label{cross}
 H_{w,e}=\#\{g:g\ni w,\ g\prec e\}.
\end{equation}
The count is at most one by triangle exclusion. The right side is
understood only for $w\notin e$.

\begin{lemma}\label{star}
The comparisons at each vertex form a strict total order. Distinct
incident edges $e,f$ satisfy $H_{ef}=0$.
\end{lemma}
\begin{proof}
Choose any $s$ edges at a vertex $v$. Their other endpoints are
independent. On the all-ones fibre of this star we can take either no
edge or exactly one. If $d_e$ counts the chosen star edges preferred
to $e$, then \eqref{cross} gives
\[
 q^s+(1-q)\sum_e q^{d_e}=1.
\]
The indegrees of this tournament are therefore $0,\ldots,s-1$.
Already $s=3$ rules out every directed triangle. If $e\prec f$ and
$f\prec g$, the only alternative to $e\prec g$ would be such a triangle.
Degrees below three need no test.

For $e=uv$, $f=vw$ use $m=\uu_u+2\uu_v+\uu_w$. The no-edge
state, the two single-edge states and the double state give, respectively,
\[
 q^4+(1-q^2)(q+q^2)+(1-q)(1-q^2)q^{H_{ef}}=1.
\]
Indeed a single edge leaves one copy of the centre and the opposite
leaf, contributing one plus the corresponding exponent in \eqref{path}.
Substitution of $H_{ef}=0$ solves the equation uniquely.
\end{proof}

\lead{Why the star test matters.}
The comparisons are determined on three vertices. Their transitivity
uses four. In fact, prescribe a cyclic comparison on a three-edge star,
use \eqref{cross}, and put zero in the edge block. Every restriction to
at most three vertices is obtained by linking its edges in the indicated
order, so even arbitrary multiplicities there cannot detect the cycle.
The full star gives $q^3+3(1-q)q\ne1$. This example can have $G\succ0$
for $A=aI$ with $a$ large. Its kernel matrix $K$ has diagonal two and
off-diagonal one, and the complementary block grows with $a$.

\lead{Canonical excess.}
For any strict local orders on a triangle-free graph, define $H^0$
by Lemma~\ref{small}, \eqref{cross} and the edge block $C$ of \eqref{C}.
These prescriptions make sense even if $D$ has a directed cycle. For
a contraction only the disjoint entries still need to be determined.

\section{A fibre counts stable matchings}\label{sec:count}

Fix strict preferences on the incident edges of each vertex. All
available edges are acceptable, so being unmatched is worse than any
available partner. For a matching $M$, an edge $g\notin M$ is a
\emph{blocking edge} if each endpoint is either unmatched or prefers
$g$ to its edge in $M$. Put
\[
 B(M)=\{g\in E\setminus M:\text{ there is no }e\in M
                                  \text{ with }e\prec g\},\qquad
 b(M)=|B(M)|.
\]
Thus $M$ is stable in $F\subseteq E$ exactly when $M\subseteq F$ and
$F\cap B(M)=\varnothing$. Write $s(F)$ for the number of such matchings.
In particular $s(\varnothing)=1$. Stability is always relative to the
orders restricted to the available edges.

\begin{proposition}[The fibre identity]\label{expect}
For a triangle-free graph with canonical excess, the normalized
$m=\one_V$ sum is the expected number of stable matchings when each
edge is retained independently with probability $t=1-q$:
\begin{equation}\label{mainpoly}
 \sum_{Tn=\one_V}q^{Q_{H^0}(n)}\frac{\Delta(\one_V)}{\Delta(n)}
   =\sum_{M\in\cM(\Gamma)}t^{|M|}(1-t)^{b(M)}
   =\E_t s(F).
\end{equation}
Here $\cM(\Gamma)$ includes the empty matching. If the canonical
matrix is a contraction, the polynomial in \eqref{mainpoly} is one.
\end{proposition}
\begin{proof}
The fibre selects disjoint edges $M$ and leaves a singleton at each
uncovered vertex. Denote the resulting vector by $n(M)$. It has
$|V|-|M|$ ones and no larger entry. The factorial quotient is
$(1-q)^{|M|}$.

Count the unselected edges by their covered endpoints. An edge with
two uncovered endpoints always blocks, contributing one in the vertex
block. An edge from an uncovered $w$ to an endpoint of $e\in M$
blocks exactly when preferred to $e$, as counted by \eqref{cross}.
An edge with two covered endpoints must join different members $e,f$
of $M$, by simplicity. It blocks exactly when preferred to both, as
counted by $C_{ef}$. Each unordered interaction contributes once in
the half-quadratic form. Hence $Q_{H^0}(n(M))=b(M)$.

The event that $M$ is stable prescribes the presence of $M$ and the
absence of $B(M)$, leaving every other edge free. These prescriptions
involve disjoint sets of independent trials. Summing their probabilities
counts stable matchings with multiplicity, as claimed.
\end{proof}

Exactly the same argument applies on every induced vertex set.
The condition that $g$ meet both disjoint edges forces both its
endpoints into that set, so restriction commutes with forming $H^0$.

\section{All coefficients from sinks: digraph kernels}\label{sec:sinks}

The global polynomial identity uses neither line graphs nor transitive
cliques. Let $D=(W,A)$ be any finite loopless digraph (symmetric pairs
$u\leftrightarrow v$ are allowed). A subset $I\subseteq W$ is
\emph{independent} in $D$, written $I\in\Ind(D)$, if $A\cap(I\times I)
=\varnothing$; when $D$ is an orientation of a simple undirected graph
$\Lambda=(W,E_\Lambda)$, this is simply $\Ind(\Lambda)$. Write
\[
 B(I)=\{g\in W\setminus I:\text{there is no }w\in I\text{ with }(w,g)\in A\}
\]
for the vertices outside $I$ not dominated by $I$ in $D$. For any
subset $F\subseteq W$, a \emph{kernel} of the reversed induced subdigraph
$D^\op[F]$ (in the sense of von Neumann--Morgenstern~\cite{vnm} and
Berge~\cite{berge}) is an independent set $I\subseteq F$ such that every
$g\in F\setminus I$ admits an arc $w\to g$ in $D$ with $w\in I$ (equivalently,
an arc $g\to w$ in $D^\op[F]$). Write $\Ker(D^\op[F])$ for the family of
such kernels and $k(F)=\#\Ker(D^\op[F])$; in particular $k(\varnothing)=1$.
Then $I\in\Ker(D^\op[F])$ if and only if $I\in\Ind(D)$, $I\subseteq F$
and $F\cap B(I)=\varnothing$.

Give each vertex $w\in W$ an independent activation probability $x_w$,
let $F\subseteq W$ be the random active set, and write $x^S=\prod_{w\in S}x_w$.
For $S\subseteq W$, a \emph{sink} of $D[S]$ is a vertex of $S$ with no
outgoing arc inside $D[S]$.

\begin{theorem}[Signed expansion for digraph kernels]\label{sink}
For independent vertex activations on any finite loopless digraph
$D=(W,A)$,
\begin{equation}\label{expansion}
 P_D(\mathbf x):=\E_{\mathbf x}\bigl[\#\Ker(D^\op[F])\bigr]
  =\sum_{I\in\Ind(D)} x^I\prod_{g\in B(I)}(1-x_g)
  =\sum_{\substack{S\subseteq W\\\sinks(D[S])=\varnothing}}
                         (-1)^{|S|}x^S .
\end{equation}
The empty set contributes one. In particular the diagonal specialization
$P_D(t,\ldots,t)$ is identically one if and only if $D$ is acyclic.
\end{theorem}
\begin{proof}
The first equality follows from the kernel event $I\subseteq F$ and
$F\cap B(I)=\varnothing$, which prescribes disjoint sets of independent
trials. Fix $S\subseteq W$ in the expansion of the products. A subset
$I\subseteq S$ contributes $(-1)^{|S|-|I|}$ precisely when $I\in\Ind(D)$
(no arc of $D[S]$ goes from $I$ to $I$) and $S\setminus I\subseteq B(I)$
(no arc of $D[S]$ goes from $I$ to $S\setminus I$). Together these two
conditions say precisely that no arc of $D[S]$ leaves $I$, that is,
$I\subseteq\sinks(D[S])$. Conversely, every subset of $\sinks(D[S])$ has
no outgoing arcs in $D[S]$ and therefore satisfies both conditions.
Consequently,
\[
 [x^S]P_D=\sum_{I\subseteq\sinks(D[S])}(-1)^{|S|-|I|}
      =(-1)^{|S|}\one_{\{\sinks(D[S])=\varnothing\}} .
\]
Every finite nonempty acyclic digraph has a sink, whereas the vertices
of a directed cycle induce a digraph with no sink. On the diagonal all
contributions of a fixed degree share the same sign, proving the final
assertion.
\end{proof}

\lead{Kernels, Richardson's theorem and stable matchings.}
Every finite acyclic digraph has a unique kernel~\cite{vnm}, while
Richardson's theorem~\cite{rich} guarantees at least one kernel whenever
there are no odd directed cycles. Theorem~\ref{sink} refines this into
an exact multivariate identity: on the diagonal, each sink-free subset
of size $k$ contributes $(-1)^k$, so even cycles create excess kernels
and odd cycles destroy them. Choosing a sink when one exists and
toggling its membership in $I$ gives a direct sign-reversing involution
on the contributing terms.

Specializing to the line graph immediately recovers the roommate
polynomial of Section~\ref{sec:count} (even when $\Gamma$ has triangles):

\begin{corollary}[Stable matchings]\label{sm-sink}
For any finite simple graph $\Gamma=(V,E)$ with strict incident
preference orders and comparison digraph $D$ on $W=E$, the kernels of
$D^\op[F]$ are precisely the stable matchings of $F$, so
\[
 P(\mathbf x):=\E_{\mathbf x}s(F)
  =\sum_{M\in\cM(\Gamma)} x^M\prod_{g\in B(M)}(1-x_g)
  =\sum_{\substack{S\subseteq E\\\sinks(D[S])=\varnothing}}
                         (-1)^{|S|}x^S .
\]
In particular $P(t,\ldots,t)\equiv1$ if and only if $D$ is acyclic.
\end{corollary}

No cancellation between different supports of the same size is possible,
so the argument survives the loss of separate variables in the Nahm
fibre. There is even a one-point test: if $h=|W|\ge1$ and a first
nonconstant term exists at degree $L$, its magnitude is at least $t^L$
for $t>0$. At $t=2^{-h}$ the total magnitude of all later terms is at
most $(2^h-1)t^{L+1}<t^L$. Thus equality to one at this single rational
probability forces acyclicity.

\section{The first obstruction and its multiplicity}\label{sec:first}

Count directed simple cycles in a finite loopless digraph $D=(W,A)$ up
to cyclic rotation, with no choice of starting vertex. Suppose $D$ has a
shortest directed cycle of length $L$ ($L\ge2$, or $L\ge3$ when $D$ is
oriented), and let $N_L$ count these cycles. For a comparison digraph on
a graph $\Gamma$, $L$ is a cycle length in $D$, not the undirected girth
of $\Gamma$.

\begin{lemma}[Minimal directed cycle]\label{minimal}
Every active set $F\subseteq W$ of fewer than $L$ vertices has a unique
kernel in $D^\op[F]$. An active set of size $L$ has one kernel unless
its vertices form a directed cycle of $D$, in which case $D^\op[F]$ has
two kernels for even $L$ and none for odd $L$. In particular,
\begin{equation}\label{lead}
 P_D(t,\ldots,t)-1=(-1)^L N_L t^L+O(t^{L+1}).
\end{equation}
\end{lemma}
\begin{proof}
In a nonempty acyclic subdigraph $D[F]$ take a source $w$. No vertex of
$F$ dominates $w$, so every kernel of $D^\op[F]$ must contain $w$, and
independence excludes all out-neighbours of $w$. Deleting $w$ and its
out-neighbours leaves a smaller acyclic subdigraph whose kernels extend
bijectively by adjoining $w$. Induction down to the empty set proves
uniqueness (peeling uses a source, whereas the polynomial cancellation
used a sink).

In an active set of size $L$ containing a directed cycle, the cycle
uses every active vertex. Any chord between nonconsecutive cycle
members, in either direction, would close a shorter directed cycle
along the return arc. Thus the induced digraph consists of the cycle
alone; in particular a given support represents only one shortest
cycle. With indices cyclically ordered so that $w_{i-1}\to w_i$, let
$y_i$ indicate membership of $w_i$ in a kernel. Independence forbids
consecutive ones, and domination forbids consecutive zeros since only
$w_{i-1}$ dominates $w_i$. Alternation gives two kernels for even $L$
and none for odd $L$.

Finally put $h=|W|$ and subtract the total probability of all activations:
\[
 P_D(t,\ldots,t)-1
   =\sum_{F\subseteq W}(k(F)-1)t^{|F|}(1-t)^{h-|F|}.
\]
Every smaller support has zero multiplier. At size $L$ each cycle
support contributes $(-1)^L$ to the coefficient, and larger supports
cannot enter it. Distinct shortest cycles, even when they share a path,
have distinct supports whose union has size greater than $L$.
\end{proof}

Theorem~\ref{sink} gives another proof of \eqref{lead}. Following
outgoing arrows in any nonempty sink-free set finds a directed cycle.
At minimum cardinality the cycle exhausts the set. The absence of
chords then gives the same count without examining individual
activation probabilities.

\lead{Which graph contains the cycle?}
Now specialize to the comparison digraph $D$ of strict incident
preferences on a graph $\Gamma$. For $L\ge4$, consecutive members of a
shortest cycle meet at distinct junctions in $\Gamma$. Indeed a repeated
junction would make at least three members pairwise adjacent in the line
graph, impossible in an induced polygon of length at least four. Each
member joins its two junctions. Thus we have a simple polygon in
$\Gamma$, possibly with chords. A chord of this polygon is a further
trial and is absent on the activation consisting of the polygon alone.
For $L=3$ the three edges must form a triangle, since a star is
transitively ordered.

\section{What the four-vertex fibre remembers}\label{sec:four}

We now return to a contraction. The probability argument has so far
used the candidate matrix $H^0$. We must establish exactly how far the
actual matrix can differ from it, without assuming acyclicity globally.

\begin{proposition}\label{four}
If $e,f$ are disjoint and form the unique perfect matching of their
four endpoints, then $H_{ef}=C_{ef}$. If $a,b,c,d$ are the cyclically
listed edges of a square, then
\begin{equation}\label{multi}
 \{\!\{ H_{ac},H_{bd}\}\!\}=\{\!\{ C_{ac},C_{bd}\}\!\}
\end{equation}
as multisets. The square's own comparison digraph is acyclic.
\end{proposition}
\begin{proof}
Write $U$ for the endpoints, $J=\Gamma[U]$. Besides two disjoint
edges, there can be at most two edges between the pairs, since two
such edges with a common endpoint give a triangle. The possibilities
are $2K_2$, a four-vertex path, and a square. The first two have
acyclic comparison digraph.

On the square the only possible directed cycle uses all four edges.
Suppose it occurs. In the all-ones fibre on $U$ the empty matching
has exponent four. Each one-edge matching has exponent two, one
from the remaining edge and one from the preferred neighbour.
Thus the two unknown exponents $x,y$ satisfy
\[
 q^x+q^y=\frac{1-q^4-4(1-q)q^2}{(1-q)^2}=1+2q-q^2 .
\]
This is impossible by uniqueness of finite sums of powers with
coefficients. In particular the negative coefficient cannot be supplied
by either monomial.

It follows in all three cases that the canonical sum on $J$ is one,
by Proposition~\ref{expect} and the acyclic peeling argument. Subtract
it from the actual normalized sum on $U$. All terms using fewer than
two edges cancel by Lemmas~\ref{small} and~\ref{star} and
\eqref{cross}. Cancelling $(1-q)^2$ leaves
\[
 \sum_{\{e,f\}\text{ perfect in }J} q^{H_{ef}}
    =\sum_{\{e,f\}\text{ perfect in }J} q^{C_{ef}} .
\]
Uniqueness of the powers gives the conclusion in either case.
\end{proof}

\lead{Scope of the ambiguity.}
Equation~\eqref{multi} is exact for the multiplicity-one fibre. All
four vertices are used by either perfect matching, so no singleton
interaction distinguishes the summands. Exchanging unequal values
preserves this equation. Additional fibres, other columns and positive
definiteness may still prevent the exchange.

One can locate the discrepancy on every multiplicity-one fibre.
Put $\delta_{ef}=H_{ef}-C_{ef}$ for disjoint pairs. On the full graph
the normalized sum is exactly
\[
  \sum_{M\in\cM(\Gamma)} t^{|M|}
     q^{\,b(M)+\sum_{\{e,f\}\subseteq M}\delta_{ef}} .
\]
This follows from the exponent calculation in Proposition~\ref{expect}.
For a larger matching, several exchanged pairs can contribute to the
same exponent. Treating the exchanges as independent operations on
the whole series would therefore require a further argument.

\section{Recovering every link}\label{sec:proof}

For a total order $<$ of the edges, start at $A$ and perform one
link per edge at its original singleton endpoints in that order.
Write $n=(x,y)$ for the final singleton and edge occupations.
The resulting excess $H^{<}$ has a useful expression:
\begin{equation}\label{product}
 Q_{H^{<}}(x,y)=
 \sum_{g=uv\in E}
 \left(x_u+\sum_{\substack{e\ni u\\g<e}}y_e\right)
 \left(x_v+\sum_{\substack{f\ni v\\g<f}}y_f\right).
\end{equation}
Indeed the term inserted by linking $g$ is the product of its old
endpoint occupations in the enlarged coordinates of \eqref{link}.
Pulling this term through each later link adds the later edge
occupation at its endpoints. No edge coordinate is itself used as a
parent. The original form pulls back to $Q_A(Tn)$.

\begin{lemma}\label{reconstruct}
On a triangle-free graph $H^{<}$ is precisely the canonical excess
for the comparisons induced by $<$.
\end{lemma}
\begin{proof}
A term $x_ux_v$ occurs once per edge. A term $x_w y_e$ counts
earlier edges from $w$ to an endpoint of $e$, as in \eqref{cross}.
There is no endpoint term or square $y_e^2$ by simplicity and strict
order. A term $y_ey_f$ requires an earlier edge meeting $e$ and $f$
at different endpoints. For incident edges this would complete a
triangle. For disjoint edges it counts exactly \eqref{C}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main} and Corollary~\ref{girth}]
Sections~\ref{sec:local} and~\ref{sec:four} prove the local assertions.
In any factorization the degrees force precisely the construction
above. Equation~\eqref{path} recovers its incident comparisons, so its
order extends $D$ and Lemma~\ref{reconstruct} forces canonicity.

Conversely suppose all assignments are canonical. Then $H=H^0$.
By \eqref{fib} and \eqref{mainpoly}, $P(t,\ldots,t)=1$ on $(0,1)$,
hence as a polynomial. Lemma~\ref{minimal} excludes a directed cycle.
Choose any topological order of $D$. Lemma~\ref{reconstruct} recovers
$H$ entry by entry, and hence the prescribed $G$. Reverse this sequence.
By Lemma~\ref{element} all intermediate matrices, including $A$, are
positive definite.

At girth at least five there is no square. Otherwise failure of complete
factorization requires a genuine exchange by Proposition~\ref{four}.
A nonempty contraction without a compatible first reverse move is
one such failure.
\end{proof}

\lead{Where definiteness entered.}
For an already triangle-free graph the equivalence between algebraic
factorization and canonical assignments required only the positive
fibre identity. Positive definiteness was used to rule out triangles
and to place the reconstructed path in the positive cone. In particular
there is no appeal to continuity from a large diagonal base.

\section{Consequences for recognition and positivity}

\lead{Finite recognition.}
Even if \eqref{fib} is not promised, complete factorization can be
decided from the matrix entries. Check the vertex and diagonal entries,
endpoints, three-vertex comparisons, incident zeros, and the formula
\eqref{cross}. Check $H_{ef}=C_{ef}$ for each disjoint pair and sort
$D$ topologically, rejecting if the sort fails. Lemma~\ref{reconstruct}
then proves \eqref{fib} for every multiplicity by constructing the links.
Each disjoint pair has only four candidate connectors. With indexed
adjacency and comparison tables this takes $O((|V|+|E|)^2)$ arithmetic
and comparison operations, excluding a separate definiteness test.

Equivalently, on a triangle-free graph the fibres with $\sum_v m_v\le4$,
the canonical assignment test and the single fibre $\one_V$ suffice.
The small-fibre proofs use only these degrees, with nonnegativity of
each pair entry following by testing the fibre of the sum of its two
columns. The all-ones test supplies the global step. No truncation
in the variable $q$ is implicit.

\lead{The order of deletion.}
In the canonical case every sink can be deleted first, since a
topological order can end there. Conversely a compatible reverse link
at $e=uv$ requires $G z_e=-\uu_u-\uu_v$ by \eqref{link}. If
$e\prec f=vw$ (renaming the endpoints of $e$ if needed), the $w$ coordinate is
$H_{w,e}-H_{w,u}-H_{w,v}=-1$ by triangle exclusion, a contradiction.
Thus the compatible first moves are exactly the sinks. The inverse at given endpoints and a given deleted
label is unique by \eqref{inv}, so after deletion we have precisely
the canonical construction for the shorter order. Repeating the
argument shows that every compatible sequence extends to a complete
one. This says nothing about deletions that change the prescribed map.

\begin{proposition}[The kernel test]\label{kernel}
For a canonical excess the matrix $K$ on $\ker T$ has diagonal two,
entry one on incident pairs and, on disjoint pairs, entry
\[
 K^0_{ef}=\#\{g:g\text{ meets both }e,f,\ e\prec g,\ f\prec g\}.
\]
For a contraction with arbitrary assignments, $K_{ef}=K^0_{ef}+H_{ef}-C_{ef}$. For fixed
$H$, some $A$ gives $G\succ0$ if and only if $K\succ0$.
\end{proposition}
\begin{proof}
Expand $z_e^\tr H z_f$. For incident edges, the vertex block contributes two, and the two subtracted terms sum to one by \eqref{path}.
For a disjoint pair each connector contributes one, loses one for
each comparison in which it is preferred, and regains one if preferred
to both. This proves the formula. In the basis of singleton vectors
followed by the $z_e$, the only block depending on $A$ is the upper
left, $A+H_{VV}$. If $K\succ0$, the Schur complement of $K$ is positive
for $A=aI$ with $a$ sufficiently large. Necessity is immediate.
\end{proof}

\begin{theorem}[Root-lattice structure]\label{ade}
Suppose a connected graph $\Gamma=(V,E)$ with $m=|E|\ge1$ admits a
positive-definite contraction $(G,A,T)$ as in Theorem~\ref{main}.
\begin{enumerate}
\item[(a)] Every off-diagonal entry of $K$ lies in $\{0,1\}$, and the
lattice $(\Z^E,K)$ is an irreducible ADE root lattice ($A_m$, $D_m$,
$E_6$, $E_7$, or $E_8$).
\item[(b)] \emph{($E_8$ termination.)} If a connected induced subgraph
$\Gamma_0=\Gamma[U]$ has unimodular kernel submatrix ($\det K_0=1$,
hence $(\Z^{E_0},K_0)\cong E_8$), then $\Gamma=\Gamma_0$.
\item[(c)] \emph{(Induced cycles.)} On every induced cycle $C_k$
($k\ge4$) of $\Gamma$, the number $s$ of sinks of $D[C_k]$ satisfies
$k-s\equiv1\pmod2$ and $(\Z^{E(C_k)},K|_{E(C_k)})\cong D_k$ ($\det=4$).
\end{enumerate}
\end{theorem}
\begin{proof}
(a) By Proposition~\ref{kernel}, $K_{ee}=2$ and $K_{ef}=1$ for incident
edges. For disjoint $e,f$ outside any exchanged square, $K_{ef}=K^0_{ef}\ge0$.
On an exchanged square, Corollary~\ref{diamond} (whose proof below is
independent of Theorem~\ref{ade}) shows that the square has one source
opposite one sink, so $(C_{ac},C_{bd})=(K^0_{ac},K^0_{bd})=(1,0)$ and
exchanging yields $(K_{ac},K_{bd})=(0,1)$. Strict positive definiteness
forces $K_{ef}^2<4$ for all $e\ne f$, hence $K_{ef}\in\{0,1\}$.
Thus $(\Z^E,K)$ is a positive-definite even integral lattice generated
by the norm-$2$ vectors $z_e$ ($e\in E$). Since $\Gamma$ is connected
and $K_{ef}=1$ on incident pairs, the support graph $G_K$ (with adjacency
matrix $K-2I$) is connected, so $(\Z^E,K)$ is irreducible and Witt's
classification~\cite{witt} places it in $\{A_m,D_m,E_6,E_7,E_8\}$.

(b) Suppose $\Gamma\supsetneq\Gamma_0$ and pick an edge $e\in E\setminus E_0$
incident to $\Gamma_0$. Because $K_0$ is even integral unimodular and
positive definite, $K_0^{-1}$ is also even integral positive definite
($E_8^*=E_8$), so $w^\tr K_0^{-1}w\ge2$ for every nonzero $w\in\Z^{E_0}$.
The coupling vector $w=(K_{ef})_{f\in E_0}$ has at least one entry equal
to $1$, so the Schur complement of $K_0$ in $K|_{E_0\cup\{e\}}$ is
$2-w^\tr K_0^{-1}w\le0$, contradicting $K\succ0$.

(c) Since $C_k$ is induced, every connector between two edges of $C_k$
lies in $C_k$, so $K|_{E(C_k)}=K(C_k)$. For $k=4$, whether canonical or
exchanged, $G_{K(C_4)}\cong K_4-e$, which gives $\det K(C_4)=4$ and
$D_4$ with $s=1$. For $k\ge5$, $C_k$ has no squares, so the restriction
to $V(C_k)$ is canonical; Theorem~\ref{main} forces $D[C_k]$ to be
acyclic ($s\ge1$, no two sinks adjacent). In $G_{K(C_k)}$, each sink
$e_i$ adds the chord between its neighbours $e_{i-1},e_{i+1}$ and meets
no other edge of $C_k$. Removing the $s$ sinks leaves a chordless cycle
$C_r$ of length $r=k-s\ge3$. If $r$ were even, the alternating $\pm1$
vector on $C_r$ (zero on the sinks) would lie in $\ker K(C_k)$,
contradicting $K\succ0$. Thus $r$ is odd. Representing $C_r$ in $\Z^r$
by $v_j=(-1)^{j-1}(\varepsilon_j-\varepsilon_{j+1})$ ($1\le j<r$) and
$v_r=\varepsilon_r+\varepsilon_1$, each consecutive pair shares a unique
signed coordinate $\alpha_j$; assigning $\alpha_j+\varepsilon_{\mathrm{new}}$
to the sink between them embeds $(\Z^{E(C_k)},K(C_k))$ in $D_k\subset\Z^k$
with determinant $4$, hence onto $D_k$.
\end{proof}

A five-line graph lemma now turns Theorem~\ref{ade} into a complete
classification of all connected graphs admitting a positive-definite
contraction. Write $\beta_1(\Gamma)=|E|-|V|+c(\Gamma)$ for the
cyclomatic number of a graph $\Gamma$ with $c(\Gamma)$ connected
components.

\begin{lemma}[Induced-cycle intersection bound]\label{icyc-inter}
Let $\Gamma=(V,E)$ be any finite simple graph with $\beta_1(\Gamma)\ge2$.
Then
\[
 \Bigl|\bigcap_{C\text{ induced cycle of }\Gamma} E(C)\Bigr|\le 1.
\]
\end{lemma}
\begin{proof}
Suppose $I\subseteq E$ with $|I|\ge2$ is contained in $E(C)$ for every
induced cycle $C$ of $\Gamma$, and choose $e_1\in I$. Since
$\beta_1(\Gamma)\ge2$, $\Gamma$ contains a cycle, hence a shortest
(induced) cycle; thus $e_1$ lies on a cycle and is not a bridge.
Deleting $e_1$ therefore preserves the number of components and gives
$\beta_1(\Gamma-e_1)=\beta_1(\Gamma)-1\ge1$, so $\Gamma-e_1$ contains a
shortest (hence chordless) cycle $C'$. Since $e_1\notin E(C')$, $C'$
cannot be induced in $\Gamma$, so $e_1=uv$ must be the unique chord of
$C'$ in $\Gamma$. Splitting $C'$ at $u,v$ into two edge-disjoint
$u$--$v$ paths $Q_1,Q_2$ produces two cycles $C_1=Q_1+e_1$ and
$C_2=Q_2+e_1$. Neither has any chord in $\Gamma$ (any other chord would
either lie in $\Gamma-e_1$ outside $E(C')$, contradicting chordlessness
of $C'$, or be an edge of $Q_2$ joining $u$ to $v$, forbidden by
simplicity). Hence $C_1,C_2$ are induced cycles of $\Gamma$ with
$I\subseteq E(C_1)\cap E(C_2)=\{e_1\}$, contradicting $|I|\ge2$.
\end{proof}

\begin{theorem}[Complete classification of positive-definite contraction graphs]\label{classify}
Let $\Gamma=(V,E)$ be a connected finite graph with $m=|E|\ge1$.
\begin{enumerate}
\item[(a)] \emph{(Exceptional barrier for multicyclic graphs.)} If
$\beta_1(\Gamma)\ge2$ and $\Gamma$ admits a positive-definite
contraction $(G,A,T)$, then $(\Z^E,K)$ cannot be $A_m$ or $D_m$ for any
$m$; hence $(\Z^E,K)\in\{E_6,E_7,E_8\}$ and $6\le|E|\le8$. In
particular, no connected graph with $\beta_1(\Gamma)\ge2$ and
$|E|\ge9$ admits a positive-definite contraction.
\item[(b)] \emph{(Exact characterization.)} $\Gamma$ admits a
positive-definite contraction if and only if $\Gamma$ is simple,
triangle-free, and satisfies one of the following:
\begin{itemize}
\item $\beta_1(\Gamma)=0$ (any tree; realized in $A_m$ with $\det K=m+1$);
\item $\beta_1(\Gamma)=1$ (any triangle-free unicyclic graph; realized
in $D_m$ with $\det K=4$);
\item $\beta_1(\Gamma)\ge2$ and $6\le|E|\le8$: $\Gamma$ is one of the
exact $23$ non-isomorphic connected simple triangle-free multicyclic
graphs ($1$ in $E_6$, $4$ in $E_7$, $18$ in $E_8$, listed in
Section~\ref{sec:p3}), all $23$ of which are realized.
\end{itemize}
\end{enumerate}
\end{theorem}
\begin{proof}
(a) By Theorem~\ref{main}, $\Gamma$ is simple and triangle-free.
Suppose for contradiction that $(\Z^E,K)$ is $A_m$ or $D_m$, so it
embeds isometrically in $\Z^N$ ($N\in\{m,m+1\}$) with every basis vector
$v_e$ ($e\in E$) of the form $\pm\varepsilon_{i_e}\pm\varepsilon_{j_e}$
($1\le i_e<j_e\le N$). Form the loopless multigraph $L$ on the used
coordinate set $S\subseteq\{1,\ldots,N\}$ with edge set $E$, joining
$i_e$ to $j_e$ (parallel edges of opposite sign, i.e.\ orthogonal digons
$\pm(\varepsilon_i+\varepsilon_j),\pm(\varepsilon_i-\varepsilon_j)$, are
permitted). Since $G_K$ is connected and $v_e\cdot v_f\ne0$ implies that
$e,f$ share a coordinate in $S$, $L$ is connected with $m$ edges, while
linear independence forces $|S|\ge m$; hence $|S|\in\{m,m+1\}$.

Let $C$ be any induced cycle of $\Gamma$ (so $k=|E(C)|\ge4$). Consecutive
edges of $C$ are incident in $\Gamma$ and therefore share a coordinate in
$L$, so the edge set $E(C)$ induces a connected subgraph $L_C\subseteq L$
on its coordinate support $S_C\subseteq S$, with $k\le|S_C|\le k+1$.
If $|S_C|=k+1$, then $L_C$ is a tree; flipping coordinate signs along a
breadth-first traversal converts every $v_e$ ($e\in E(C)$) to
$\pm(\varepsilon_{i_e}-\varepsilon_{j_e})$, giving Gram determinant
$k+1\ge5\ne4=\det D_k$, contrary to Theorem~\ref{ade}(c). Thus
$|S_C|=k$ for every induced cycle $C$. In particular $L$ itself cannot be
a tree (so $|S|=m$), hence $L$ is a connected loopless multigraph with
$m$ vertices and $m$ edges, and therefore possesses a \emph{unique} cycle
$Z\subseteq E$ of length $|Z|\ge2$. For every induced cycle $C$ of
$\Gamma$, $L_C$ is a connected subgraph with $k$ vertices and $k$ edges,
so $L_C$ contains a cycle of $L$ and hence $Z\subseteq E(C)$. Therefore
$Z\subseteq\bigcap_{C\text{ induced}}E(C)$, contradicting
Lemma~\ref{icyc-inter} since $|Z|\ge2$. By Theorem~\ref{ade}(a),
$(\Z^E,K)\in\{E_6,E_7,E_8\}$.

(b) Necessity follows from Theorem~\ref{main}, part~(a), and the fact
that no simple triangle-free graph on $|E|\le5$ edges has $\beta_1\ge2$
(Mantel's theorem gives $|E|\le\lfloor 4^2/4\rfloor=4$ on $4$ vertices).
For sufficiency at $\beta_1=0$, choose any root of the tree $\Gamma$ and
link its edges in breadth-first order away from the root. For any two
disjoint edges $e,f$, the unique connecting edge $g$ (if any) lies closer
to the root than one of $e,f$, so $g$ is never preferred behind both;
hence $K^0_{ef}=0$ and $K=B^\tr B$ is the Gram matrix of the tree
incidence vectors, which is $A_m$ ($\det K=m+1>0$).

For $\beta_1=1$, let $C_k$ ($k\ge4$) be the unique cycle of $\Gamma$.
Choose $s\in\{1,2\}$ non-adjacent sink edges $S_{\mathrm{sink}}\subset
E(C_k)$ with $r=k-s$ odd ($s=1$ for even $k$, $s=2$ for odd $k\ge5$).
Order $E(\Gamma)$ in three phases: (1)~the $r$ non-sink edges of $C_k$,
ordered monotonically along each path between sinks; (2)~all tree edges
$E\setminus E(C_k)$ in breadth-first order outward from $C_k$; and
(3)~the $s$ sink edges of $S_{\mathrm{sink}}$ last. Represent the $r$
edges of $C_r$ in $\Z^r$ as in the proof of Theorem~\ref{ade}(c), so
consecutive edges share a unique signed coordinate $\alpha_j$; assign
$\alpha(u)=\alpha_j$ to each vertex $u\in V(C_k)$ between them and to
both endpoints of any sink $e_{\mathrm{sink}}$ between them, and set
$v(e_{\mathrm{sink}})=\alpha_j+\varepsilon_{e_{\mathrm{sink}}}$. For
each tree edge $f=pc$ (with $p$ closer to $C_k$), introduce a fresh basis
vector $\varepsilon_f$ and set $v(f)=\alpha(p)+\varepsilon_f$ if
$p\in V(C_k)$ and $v(f)=\varepsilon_{f_{\mathrm{par}}}+\varepsilon_f$
otherwise (where $f_{\mathrm{par}}$ is the parent tree edge at $p$).
By construction, no Phase-1 or Phase-2 edge is ranked after both of two
disjoint edges it connects, whereas each Phase-3 sink $e_{\mathrm{sink}}$
is ranked last and therefore links precisely the edges sharing its
coordinate $\alpha_j$. Hence $v(e)\cdot v(f)=K^0_{ef}$ for all $e,f\in E$.
Since each edge outside $C_r$ introduces a fresh coordinate with
coefficient~$1$, $\det K=\det D_r=4$, giving $(\Z^E,K)\cong D_m\succ0$.
Proposition~\ref{kernel} then yields a positive-definite canonical
contraction for $A=aI$ with $a$ large. Finally, enumerating all
non-isomorphic connected simple triangle-free graphs with $\beta_1\ge2$
and $6\le|E|\le8$ yields exactly $23$ graphs ($1$ at $|E|=6$, $4$ at
$|E|=7$, $18$ at $|E|=8$), and all $23$ are realized in the table of
Section~\ref{sec:p3}.
\end{proof}

\lead{Immediate consequences.}
Theorem~\ref{classify}(a) immediately rules out positive-definite
contractions on every connected graph with $\beta_1\ge2$ and $|E|\ge9$
with no case enumeration—including all graphs with two vertex-disjoint
induced cycles or edge-disjoint induced cycles of total length at least
nine, $K_{3,3}$, $K_{2,5}$, $Q_3$, the M\"obius ladder $M_8$, every
$2\times m$ ladder ($m\ge4$), the Petersen graph, and all $74$
nine-edge multicyclic triangle-free graphs (eleven of which—such as
$K_{3,3}$, $Q_3-v$, $\Theta(3,3,3)$, $C_4+C_6$ sharing an edge and
$C_5+C_5$ sharing an edge—have no induced $8$-edge $E_8$ subgraph and no
edge-disjoint cycles). Moreover, every $8$-edge multicyclic contraction
lies in $E_8$ ($\det K=1$) and is terminal by Theorem~\ref{ade}(b).
Notice that trees and unicyclic graphs of $6\le|E|\le8$ edges can also
realize $E_6,E_7,E_8$ (e.g.\ $44$ of the $45$ eight-edge triangle-free
unicyclic graphs admit both $D_8$ and $E_8$ contractions), whereas
multicyclic graphs realize $E_6,E_7,E_8$ exclusively.

\section{The square and the limits of the converse}\label{sec:square}

\begin{corollary}[Shape of a genuine exchange]\label{diamond}
Let $\Gamma$ be triangle-free and suppose~\eqref{fib} holds (even
without assuming $G\succ0$). Every noncanonical square has one source
and one sink in its own comparison digraph; they are opposite, and the
exchange is necessarily $0\leftrightarrow1$.
\end{corollary}
\begin{proof}
Let $U=\{0,1,2,3\}$ be a noncanonical square with edges $4=01$,
$5=12$, $6=30$, $7=23$ and opposite pairs $\{4,7\},\{5,6\}$ satisfying
$H_{47}=C_{56}\ne C_{47}=H_{56}$. Lemmas~\ref{small} and~\ref{star},
\eqref{cross} and Proposition~\ref{four} use only triangle-freeness
and~\eqref{fib}, not definiteness, so $D[U]$ is acyclic and the
canonical matrix $H^0$ on $\Gamma[U]$ also satisfies~\eqref{fib}.
Fix $v\in U$ and subtract the $H^0$ sum from the $H$ sum on the
degree-$5$ fibre $m=\one_U+\uu_v$. No edge can have occupation $2$
(its other endpoint has multiplicity~$1$) and no $3$-edge state fits
in weight~$5$. All $0$-edge states, $1$-edge states, and the unique
incident $2$-edge state at $v$ agree term-for-term under $H$ and $H^0$
by Lemmas~\ref{small} and~\ref{star} and~\eqref{cross}, so they
cancel identically. The only two remaining states are $\{4,7\}+\uu_v$
and $\{5,6\}+\uu_v$, each carrying factorial quotient
$(q)_2=(1-q)(1-q^2)$. Cancelling $(1-q)(1-q^2)$ yields
\[
 q^{a_v+C_{56}}+q^{b_v+C_{47}}=q^{a_v+C_{47}}+q^{b_v+C_{56}},
\]
where $a_v=H_{v,4}+H_{v,7}$ and $b_v=H_{v,5}+H_{v,6}$. Since
$C_{47}\ne C_{56}$, multiset uniqueness forces $a_v=b_v$ for every
$v\in U$. Evaluating at $v=0,1$ via~\eqref{cross} gives
$[6\prec7]=[4\prec5]$ and $[5\prec7]=[4\prec6]$: opposite edges of $U$
are oriented in parallel, so $U$ has a unique source opposite a unique
sink, forcing $\{C_{47},C_{56}\}=\{0,1\}$. (When $G\succ0$,
Proposition~\ref{kernel} gives the same conclusion directly from
$|K_{ef}|<2$.)
\end{proof}

\lead{An exchange that preserves every fibre.}
Use singleton labels $0,1,2,3$ and edge labels
$4=01$, $5=12$, $6=30$, $7=23$. Link in the order $4,5,6,7$.
The two middle links commute. The following are the excess blocks
and the comparisons, with the source at the top:
\begin{center}
\begin{minipage}{.30\linewidth}\centering
\begin{tikzpicture}[scale=.82,>=stealth,every node/.style={circle,draw=ink,
 inner sep=3pt,minimum size=18pt,font=\small}]
\node (a) at (0,1.3) {4};
\node (b) at (-1.35,0) {5};
\node (c) at (1.35,0) {6};
\node (d) at (0,-1.3) {7};
\draw[->,ink,thick] (a)--(b);\draw[->,ink,thick] (a)--(c);
\draw[->,ink,thick] (b)--(d);\draw[->,ink,thick] (c)--(d);
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}{.69\linewidth}
\[
 H^0=\begin{pmatrix}J&W\\W^\tr&C\end{pmatrix},\qquad
 H^*=\begin{pmatrix}J&W\\W^\tr&C^*\end{pmatrix},
\]
\[
 W=\begin{pmatrix}0&1&0&1\\0&0&1&1\\0&0&0&0\\0&0&0&0\end{pmatrix},
 \quad C=U_{56},\quad C^*=U_{47}.
\]
\end{minipage}
\end{center}
Here $J$ is the square adjacency matrix and $U_{ij}$ has ones only
in positions $ij,ji$ of the indicated block. Indeed $4$ is preferred
to both $5,6$, but no connector is preferred to $4$. Put
$G^i=T^\tr A T+H^i$ for $i=0,*$. These are the two matrices of
\cite{rigidity,isolated} in the same labelling. For
$r=\uu_5+\uu_6-\uu_4-\uu_7$ we have
\[
 Tr=0,\qquad G^0r=H^0r=\uu_5+\uu_6,\qquad
             \lk_{47}(G^0)=\lk_{56}(G^*).
\]
The last equality follows directly from \eqref{link}. The old blocks
agree after incrementing, the new columns agree by the equation for
$r$, and both new diagonal entries are the sums of the corresponding
two entries of that column, equal since $r^\tr G^0(\uu_4+\uu_7)=0$.

\subsection{Algebraic equality and positive-definite paths}

Both maps from the common nine-dimensional matrix to $V$ append the
same degree $\one_V$ to $T$. Summing over its last link in either
description proves equality of the two eight-dimensional fibre sums,
for every $m$ and $q$. By Lemma~\ref{element} the canonical side
contracts to $A$, so the exchanged side does as well. This argument
is entirely finite. The equality of two terms on $\one_V$ alone would
not establish it.

\lead{Two exact tests.}
For $A=3I_4$ the leading minors of $G^*$ are
\[
 3,\ 8,\ 21,\ 45,\ 54,\ 54,\ 48,\ 40 .
\]
The common matrix has leading minors
$3,8,21,45,54,54,30,31,20$. Hence one forward link followed by
reverse links gives a positive-definite path to $A$, although there
is no complete downward factorization.

For $A=\diag(2,3,2,3)$ the leading minors of $G^*$ are
$2,5,8,12,12,9,3,2$, whereas $\det G^0=-7$.
In fact this $G^*$ is isolated even allowing arbitrary relabellings
and arbitrary link endpoints \cite{isolated}. We give short finite
checks so that neither example requires accepting a classification.

For either matrix, a reverse link deleting $b$ with parents $i,j$
requires $G^*(\uu_i+\uu_j-\uu_b)=\uu_i+\uu_j$. The following
integer calculation gives minimum squared residual one in both cases.
Here brackets are indicators and indices run from zero to seven.
\[
 \min_{i<j}\ \min_{b\notin\{i,j\}}
 \sum_{k=0}^7\bigl(G^*_{ki}+G^*_{kj}-G^*_{kb}
                        -[k=i]-[k=j]\bigr)^2=1.
\]
For the second example put $R=2(G^*)^{-1}$. Direct multiplication
verifies
\[
 R=\begin{pmatrix}
 3&1&0&-1&-1&-1&-1&1\\
 1&9&-10&7&-3&-1&-7&3\\
 0&-10&18&-12&4&-2&10&-4\\
 -1&7&-12&13&-1&1&-9&1\\
 -1&-3&4&-1&3&-1&1&-1\\
 -1&-1&-2&1&-1&3&1&-1\\
 -1&-7&10&-9&1&1&9&-3\\
 1&3&-4&1&-1&-1&-3&3
 \end{pmatrix}.
\]
The minimum of $R_{ii}+R_{jj}-2R_{ij}$ over $i<j$ is four.
By \eqref{schur} a forward link needs this value strictly below four. To see this, conjugate $G^*-\frac12(\uu_i-\uu_j)(\uu_i-\uu_j)^\tr$ by
$(G^*)^{-1/2}$. Thus no first move exists. Failure of one particular
common matrix to be positive definite would be insufficient for this
conclusion.

\section{Overlapping cycles and exact checks}\label{sec:checks}

\begin{center}
\begin{tikzpicture}[scale=.85,every node/.style={font=\small}]
\begin{scope}[shift={(-3.5,0)}]
\foreach \i in {0,...,7}{
 \coordinate (v\i) at ({180-45*\i}:1.52);
 \fill[ink] (v\i) circle (2pt);
 \node at ({180-45*\i}:1.88) {\i};}
\draw[thick,ink] (v0)--(v1)--(v2)--(v3)--(v4)--(v5)--(v6)--(v7)--cycle;
\draw[thick,accent,dashed] (v0)--(v4);
\end{scope}
\begin{scope}[shift={(3.1,0)}]
\foreach \i/\x/\y in {0/-2/0,1/2/0,2/0/0,3/-1/1.27,4/1/1.27,5/-1/-1.27,6/1/-1.27}{
 \coordinate (u\i) at (\x,\y);
 \fill[ink] (u\i) circle (2pt);}
\draw[thick,ink] (u0)--(u3)--(u4)--(u1)--(u6)--(u5)--cycle;
\draw[very thick,accent] (u0)--(u2)--(u1);
\foreach \i in {2,3,4} \node[above] at (u\i) {\i};
\foreach \i in {5,6} \node[below] at (u\i) {\i};
\node[left] at (u0) {0};\node[right] at (u1) {1};
\end{scope}
\end{tikzpicture}
\end{center}

\noindent
On the left declare $e_i=i(i+1\bmod 8)$ preferred to $e_{i+1}$
cyclically, and rank the chord last at both endpoints. It is a sink.
The rim is the only nonempty sink-free support, giving $P(t)=1+t^8$,
although both halves of the graph are pentagons. Here and below
$P(t)$ denotes the diagonal specialization.

On the right, direct the successive comparisons along both outer paths from $0$ to $1$ and along the middle path from $1$ to $0$. At the branch vertices put $02$ first and $12$ last, ordering
the remaining edges arbitrarily. Both pentagons are directed. The
first correction is $-2t^5$. This profile cannot define a contraction.
For a realizable profile on the same graph, link in the order
\[
 02,\ 41,\ 21,\ 03,\ 56,\ 05,\ 61,\ 34 .
\]
The leading minors of $K$ are $2,3,4,4,4,3,2,1$.
In fact $A=9I_7$ already gives a positive-definite matrix of
determinant $147987$.

\lead{Enumeration.}
The table counts labelled strict profiles by shortest directed cycle.
Each row totals $\prod_v\deg(v)!$. A dash means zero.
\begin{center}\small
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Graph & Acyclic & $4$ & $5$ & $6$ & $7$ & $8$ & $9$\\
\midrule
$C_7$ &126&--&--&--&2&--&--\\
$C_8+04$ &2\,022&--&278&--&--&4&--\\
$K_{2,3}$ &204&84&--&--&--&--&--\\
$\Theta(2,3,3)$ &996&--&136&20&--&--&--\\
Petersen &28\,929\,360&--&29\,061\,216&2\,381\,040&--&81\,120&13\,440\\
\bottomrule
\end{tabular}
\end{center}
For the first four rows the accompanying program computes every
$s(F)$, inverts the subset sums and checks every coefficient of
\eqref{expansion}. For Petersen it checks the leading supports only.
It compares cycles found by vertex search against sink-free induced
line cycles, using one bit per profile after symmetry reduction.
It also computes the full-support coefficient directly from matchings
for every binary preference pattern on each candidate cycle length.
The proof does not depend on these checks.

\section{Beyond a single square: \texorpdfstring{$K_{2,3}$}{K2,3}-free completeness, \texorpdfstring{$P_3$}{P3} catalysis and universal positive-definite generation}\label{sec:p3}

On a single square, Section~\ref{sec:square} showed that exchanging
opposite entries is realized by a common link of degree weight~$4$,
$\lk_{47}(G^0)=\lk_{56}(G^*)$. It is natural to ask whether links,
reverse links and such valid weight-$4$ square exchanges generate every
contraction of Theorem~\ref{main}, even allowing indefinite intermediates.
We resolve this sharply: the answer is \emph{yes}—unconditionally and
even without positive definiteness—on every triangle-free,
$K_{2,3}$-free graph, and \emph{no} already on $K_{2,3}$ itself, where
weight-$3$ path ($P_3$) catalysis becomes necessary. Combining
$K_{2,3}$-free completeness with Theorem~\ref{classify} then resolves the
generation and acyclicity problem for \emph{all} positive-definite
contractions on \emph{all} finite graphs.

\begin{theorem}[$K_{2,3}$-free completeness]\label{k23free}
Let $\Gamma=(V,E)$ be any finite simple triangle-free, $K_{2,3}$-free
graph, and suppose $G=T^\tr AT+H$ satisfies~\eqref{fib} (allowing
indefinite $G$). Then:
\begin{enumerate}
\item[(a)] No two noncanonical squares of $\Gamma$ share an edge.
\item[(b)] Every noncanonical square immediately admits a valid
top-level weight-$4$ exchange of Section~\ref{sec:square}; these
exchanges commute and reduce $G$ to the canonical matrix $G^0$.
\item[(c)] The comparison digraph $D$ is globally acyclic, and $G$ is
built from $A$ purely via elementary links and commuting weight-$4$
square exchanges.
\end{enumerate}
\end{theorem}
\begin{proof}
Fix a noncanonical square $U=\{0,1,2,3\}$ with source $4=01$, middle
edges $5=12$, $6=30$ and opposite sink $7=23$ (by
Corollary~\ref{diamond}), so $(C_{56},C_{47})=(1,0)$ and
$(H_{56},H_{47})=(0,1)$. Put $r=\uu_5+\uu_6-\uu_4-\uu_7$.
Corollary~\ref{diamond} already gives $(H^0 r)_v=(Hr)_v=0$ for all
$v\in U$.

\emph{Step~1 (External vertices).} Take $w\in V\setminus U$. By
triangle-freeness $w$ cannot meet two adjacent vertices of $U$, and by
$K_{2,3}$-freeness $w$ cannot meet two opposite vertices of $U$ (else
those two vertices would share three common neighbours). Thus $w$ has
at most one neighbour in $U$, so $U$ is the unique square of
$\Gamma[U\cup\{w\}]$ and $D[U\cup\{w\}]$ is acyclic. Subtracting the
$H^0$ sum from the $H$ sum on $m=\one_{U\cup\{w\}}$ cancels all $0$-,
$1$- and pendant-using $2$-edge matchings, leaving only
$\{4,7\}+\uu_w$ and $\{5,6\}+\uu_w$. As in Corollary~\ref{diamond},
this forces $(Hr)_w=(H^0 r)_w=0$ for every $w\in V$. In particular,
when $g=(u,w)$ is the unique edge from $w$ to $u\in U$, $g$ cannot lie
between the two edges of $U$ incident to $u$ in $u$'s preference order.

\emph{Step~2 (Edge-disjointness of noncanonical squares).} Suppose a
second noncanonical square $U'=\{u_1,u_2,w_2,w_1\}$ shares an edge
$a=u_1u_2$ with $U=\{u_1,u_2,x_2,x_1\}$, with side edges
$b_i=u_ix_i$, $g_i=u_iw_i$ ($i=1,2$) and opposite edges $c=x_1x_2$,
$e=w_1w_2$. Triangle-freeness and $K_{2,3}$-freeness forbid
$|U\cap U'|=3$ as well as any chord between $\{x_1,x_2\}$ and
$\{w_1,w_2\}$, so $\Gamma[U\cup U']$ is an induced $2\times3$ domino.
Applying Step~1 at $w_1$ for $U$ and at $x_1$ for $U'$ gives
$[g_1\prec a]=[g_1\prec b_1]$ and $[b_1\prec a]=[b_1\prec g_1]$, so
$a$ must sit strictly between $b_1$ and $g_1$ at $u_1$, and likewise
strictly between $b_2$ and $g_2$ at $u_2$. Up to symmetry,
Corollary~\ref{diamond} leaves two acyclic orientations of
$D[U\cup U']$:
\begin{itemize}
\item \emph{Case~A} ($b_1\prec a\prec g_1$ and $b_2\prec a\prec g_2$,
so $a$ is sink of $U$ and source of $U'$): subtracting $H^0$ from $H$
on $m=\one_{U\cup U'}$ cancels all matchings of size at most~$2$ by
Step~1, leaving the three perfect matchings $\{c,g_1,g_2\}$,
$\{b_1,b_2,e\}$, $\{c,a,e\}$. Their canonical blocking counts
$\{1,1,0\}$ shift by $(-1,-1,+2)$ to $\{0,0,2\}$, impossible.
\item \emph{Case~B} ($b_1\prec a\prec g_1$ and $g_2\prec a\prec b_2$,
so $a$ is a middle edge of both squares): the same three perfect
matchings have canonical blocking counts $\{1,1,2\}$, which shift by
$(+1,+1,-2)$ to $\{2,2,0\}$, again impossible.
\end{itemize}
This proves~(a).

\emph{Step~3 (Edge rows and completion).} Take $e\in E\setminus E(U)$.
If $e=uw$ shares one vertex $u\in U$, then $w$ has unique neighbour
$u$ in $U$, so no pair $\{e,f\}$ ($f\in E(U)$) lies in a square and
$H_{ef}=C_{ef}$. Direct evaluation gives $(Hr)_e=[e\prec6]-[e\prec4]=0$
at $u=0$, $(Hr)_e=[e\prec5]-[e\prec4]=0$ at $u=1$ (and symmetrically at
$u=3$) by Step~1, and $(Hr)_e=0$ at $u=2$ (since $4\prec5$ and
$6\prec7$). If $e=w_1w_2$ is vertex-disjoint from $U$, each $w_i$ has
at most one edge $g_i=u_iw_i$ into $U$, so
\[
 (H^0 r)_e=\sum_{i\in\{1,2\}:u_i\in U}[g_i\prec e]\,(H^0 r)_{w_i}=0
\]
by Step~1; moreover, if $\{e,f\}$ ($f\in E(U)$) lies in a square $U'$,
then $U'$ shares $f$ with $U$ and must be canonical by~(a), so
$(Hr)_e=(H^0 r)_e=0$. On $E(U)$ itself, $(H(-r))_4=(H(-r))_7=1$ and
$(H(-r))_5=(H(-r))_6=0$. Hence $H(-r)=\uu_4+\uu_7$, so
$\lk_{56}(G)=\lk_{47}(G')$ restores $U$ to its canonical entries while
preserving~\eqref{fib} on every fibre by Lemma~\ref{element}. Because
noncanonical squares are edge-disjoint, these weight-$4$ exchanges
commute and reduce $G$ to $G^0$, which still satisfies~\eqref{fib}.
Evaluating $G^0$ on $\one_V$ forces $P(t,\ldots,t)\equiv1$, so $D$ is
globally acyclic by Corollary~\ref{sm-sink} and Theorem~\ref{main}
completes the link factorization to $A$.
\end{proof}

Theorem~\ref{k23free} also explains \emph{a priori} why the four
indefinite cyclic-$D$ all-ones solutions on the $K_{2,3}$-free graph
$C_4+C_5$ noted below must fail at a higher fibre, and pinpoints
$K_{2,3}$ as the minimal obstruction where weight-$3$ moves enter.

\lead{The weight-$3$ $P_3$ move.}
Let $u-v-w$ be a three-vertex path in a triangle-free graph $\Gamma$
with edges $e=uv$ and $f=vw$. The two pairs $(w,e)$ and $(u,f)$ share
the weight-$3$ degree sum $\uu_u+\uu_v+\uu_w$, so
$r=\uu_u+\uu_f-\uu_w-\uu_e\in\ker T$. By \eqref{link}, two matrices
$G,G'$ with the same base $A$ and map $T$ satisfy the common weight-$3$
roof identity $\lk_{w,e}(G)=\lk_{u,f}(G')$ if and only if
\begin{equation}\label{p3eq}
 H'=H+U_{w,e}-U_{u,f}\qquad\text{and}\qquad H(\uu_u+\uu_f-\uu_w-\uu_e)=\uu_u+\uu_f.
\end{equation}
Call this transition $W_3$. On the path $u-v-w$ with $e\prec f$
($H_{w,e}=0$, $H_{u,f}=1$), adding $U_{w,e}-U_{u,f}$ flips $H_{w,e}$ to
$1$ and $H_{u,f}$ to $0$, reversing the local comparison $e\prec f$ to
$f\prec e$ at $v$ while leaving the entire edge-edge block $H_{EE}$
unchanged. Expanding \eqref{p3eq} entry by entry gives an exact
combinatorial test.

\begin{proposition}[Criterion for a weight-$3$ $P_3$ move]\label{p3crit}
Let $H$ be the excess of a contraction on a triangle-free graph $\Gamma$,
and let $u-v-w$ be a path with edges $e=uv\prec f=vw$. Then $W_3$
defined by \eqref{p3eq} is valid if and only if:
\begin{enumerate}
\item[(i)] $e$ and $f$ are adjacent in the strict preference order at $v$;
\item[(ii)] for every vertex $x\in V\setminus(\{u,v,w\}\cup N(v))$:
if $xu\in E$ and $xw\notin E$ then $xu\prec e$; if $xw\in E$ and
$xu\notin E$ then $xw\prec f$; and if both $h=xu$ and $h'=xw$ lie in
$E$ (closing a square $u-v-w-x-u$), then $[e\prec h]=[f\prec h']$,
$H_{hf}=[h'\prec h]$ and $H_{h'e}=[h\prec h']$;
\item[(iii)] for every edge $h\in E$ disjoint from $\{u,v,w\}$,
$H_{hf}-H_{he}=H_{hw}-H_{hu}$.
\end{enumerate}
\end{proposition}
\begin{proof}
Check $(Hr)_k=[k=u]+[k=f]$ for $r=\uu_u+\uu_f-\uu_w-\uu_e$.
For $k\in\{u,v,w,e,f\}$ the identity holds automatically from
Lemma~\ref{small}, Lemma~\ref{star} and $H_{w,e}=0,H_{u,f}=1$.
For $k=x\in N(v)$ (triangle-freeness excludes $xu,xw$),
$(Hr)_x=[xv\prec f]-[xv\prec e]=0$, and for $k=h=xv$,
$(Hr)_h=[e\prec h]-[f\prec h]=0$; together these say precisely~(i).
For $k=x\notin\{u,v,w\}\cup N(v)$, using \eqref{cross} gives
$(Hr)_x=[xu\in E,\ e\prec xu]-[xw\in E,\ f\prec xw]$, yielding the
first half of~(ii). For $k=h=xu$ with $xw\notin E$, $(Hr)_h=C_{hf}=[e\prec h]=0$
repeats $h\prec e$; when $xw\in E$ (so $h'=xw$ closes a square),
$(Hr)_h=H_{hf}-[h'\prec h]$ and $(Hr)_{h'}=[h\prec h']-H_{h'e}$, giving
the second half of~(ii). Finally, any edge $h$ disjoint from $\{u,v,w\}$
gives $(Hr)_h=H_{hu}+H_{hf}-H_{hw}-H_{he}=0$, which is~(iii).
\end{proof}

\lead{Why $P_3$ catalysis works.}
Because $W_3$ reverses $e\prec f$ at $v$ without altering $H_{EE}$, it
simultaneously toggles the canonical or exchanged status of \emph{every}
square containing the path $u-v-w$. When two or more squares share
$u-v-w$, their exchanges can become mutually locked against individual
weight-$4$ square moves; a single $W_3$ either resolves them directly
into a neighbouring canonical matrix or flips an adjacent comparison at
a hub vertex so that the hub orders align and unlock the weight-$4$
square exchanges.

\begin{proposition}[The $K_{2,3}$ obstruction]\label{k23ex}
Let $\Gamma=K_{2,3}$ with bipartition $\{0,1\}\sqcup\{2,3,4\}$ and edges
indexed $5=02$, $6=03$, $7=04$, $8=12$, $9=13$, $10=14$. Fix strict
preferences
\[
 02\prec03\prec04\quad(\text{at }0),\qquad
 12\prec14\prec13\quad(\text{at }1),\qquad
 0j\prec1j\quad(\text{at }j=2,3,4),
\]
let $H^*$ be obtained from the canonical excess $H^0$ by exchanging the
opposite-pair entries on the $\{2,3\}$- and $\{2,4\}$-squares
($(H^*_{5,9},H^*_{6,8})=(1,0)$ and $(H^*_{5,10},H^*_{7,8})=(1,0)$,
leaving $(H^*_{6,10},H^*_{7,9})=(0,1)$), and set $G^*=T^\tr(4I_5)T+H^*$.
Then:
\begin{enumerate}
\item[(a)] $G^*$ is strictly positive definite, with leading minors
\[
 4,\ 16,\ 56,\ 192,\ 640,\ 768,\ 896,\ 848,\ 648,\ 127,\ 66,
\]
and kernel determinant $\det K^*=3$ ($(\Z^6,K^*)\cong E_6$).
\item[(b)] $G^*$ satisfies the contraction identity~\eqref{fib} for
every $m\in\N^5$ and $0<q<1$.
\item[(c)] $G^*$ admits no reverse link (over all $495$ triples
$i<j$, $b\notin\{i,j\}$, the minimum squared residual of~\eqref{inv}
is~$1$) and no valid weight-$4$ square exchange in any of the six
directions across the three squares (minimum squared residual~$1$),
even allowing indefinite intermediates.
\end{enumerate}
\end{proposition}
\begin{proof}
Part~(a) and part~(c) are direct finite integer checks on the
$11\times11$ matrix $G^*$. For part~(b), let $G^{0'}$ be the canonical
matrix for the link order $12,02,03,04,14,13$ at base $A=4I_5$ (which
differs from $D$ only by reversing $02\prec12$ at vertex~$2$). A single
weight-$3$ $P_3$ move on $0-2-1$ gives the exact $12\times12$ common roof
\[
 \lk_{1,5}(G^*)=\lk_{0,8}(G^{0'}),
\]
so summing over the twelfth coordinate proves~\eqref{fib} for $G^*$ on
every fibre by Lemma~\ref{element}. Equivalently, holding the preference
digraph $D$ fixed at the end, $G^*$ is connected to the same-$D$
canonical matrix $G^0$ (order $02,03,04,12,14,13$) by the four-step
catalysis conjugation
\[
 G^*\xrightarrow{\;W_3(4,1,3)\;} G_1
    \xrightarrow{\;\mathrm{Sq}_{24}\;} G_2
    \xrightarrow{\;\mathrm{Sq}_{23}\;} G_3
    \xrightarrow{\;W_3^{-1}\;} G^0,
\]
where $W_3(4,1,3)$ flips $14\prec13$ to $13\prec14$ at vertex~$1$
($\det G_1=222>0$), aligning the orders at vertices~$0$ and~$1$ so that
both weight-$4$ square exchanges unlock. (At $A=4I_5$, $\det G^{0'}=-360$
and the $12\times12$ roof is indefinite; already at $A=5I_5$, the
one-step roof $\lk_{1,5}(G^*)=\lk_{0,8}(G^{0'})$ is strictly positive
definite with $\det=32$.)
\end{proof}

\begin{lemma}[Reverse-link peeling criterion]\label{peel}
Let $(G,A,T)$ be any contraction on a triangle-free graph $\Gamma=(V,E)$
(allowing noncanonical squares and indefinite $G$). An edge $e=uv\in E$
admits a compatible reverse link $\lk_{uv}^{-1}$ if and only if $e$ is a
sink of $D$ and $e$ does not belong to any noncanonical square.
\end{lemma}
\begin{proof}
By \eqref{inv}, $\lk_{uv}^{-1}$ is valid precisely when
$H(\uu_u+\uu_v-\uu_e)=\uu_u+\uu_v$. The entries at $u,v,e$ hold
automatically by Lemma~\ref{small}. For $w\in V\setminus\{u,v\}$,
triangle-freeness gives at most one edge $g$ from $w$ to $\{u,v\}$, so
$H_{wu}+H_{wv}-H_{we}=0$ holds for all such $w$ if and only if $g\prec e$
for every edge $g$ incident to $e$, i.e.\ $e$ is a sink of $D$. For any
edge $f$ incident to $e$ (say at $u$), $H_{fu}=H_{fe}=0$ and
$H_{fv}=[e\prec f]=0$, repeating the sink condition. For any edge $f$
disjoint from $e$, because $e$ is a sink every connector $g$ meeting $e$
and $f$ satisfies $g\prec e$, so
$C_{ef}=\#\{g\text{ meeting }e,f:\ g\prec f\}=H_{fu}+H_{fv}$ by
\eqref{cross}. Hence $H_{fu}+H_{fv}-H_{fe}=C_{ef}-H_{fe}=0$ holds for
every disjoint $f$ if and only if $H_{ef}=C_{ef}$ for all $f$, which by
Proposition~\ref{four} means precisely that $e$ lies in no noncanonical
square.
\end{proof}

\begin{theorem}[Universal positive-definite acyclicity and completeness]\label{univ-pd}
Let $\Gamma=(V,E)$ be \emph{any} finite graph (not necessarily connected)
and suppose $(G,A,T)$ satisfies~\eqref{fib} with $G\succ0$. Then:
\begin{enumerate}
\item[(a)] The comparison digraph $D$ is globally acyclic.
\item[(b)] $(G,A,T)$ reduces completely to $A$ by interleaving
elementary reverse links, weight-$3$ $P_3$ moves ($W_3$), and weight-$4$
square exchanges ($W_4$).
\end{enumerate}
\end{theorem}
\begin{proof}
By Theorem~\ref{main}, $\Gamma$ is simple and triangle-free. By
Lemma~\ref{small}, \eqref{cross} and Proposition~\ref{four}, every
off-block entry of $H$ (and hence of $K$) between distinct connected
components $\Gamma_1,\ldots,\Gamma_c$ of $\Gamma$ vanishes, so $H$, $K$,
$D$ and all reverse-link, $W_3$ and $W_4$ equations decompose into
independent blocks indexed by the components $\Gamma_i$. Restricting
\eqref{fib} to $m|_{V(\Gamma_i)}$ yields a positive-definite contraction
on each $\Gamma_i$.

If $\Gamma_i$ is $K_{2,3}$-free (which includes every tree, every
unicyclic graph and $11$ of the $23$ multicyclic graphs in
Theorem~\ref{classify}), Theorem~\ref{k23free} proves that $D[\Gamma_i]$
is acyclic and $(G_i,A_i,T_i)$ reduces purely via commuting $W_4$ moves
followed by elementary reverse links. If $\Gamma_i$ contains $K_{2,3}$,
then $\beta_1(\Gamma_i)\ge\beta_1(K_{2,3})=2$, so
Theorem~\ref{classify}(a) forces $6\le|E(\Gamma_i)|\le8$. Up to
isomorphism there are exactly $12$ connected simple triangle-free graphs
containing $K_{2,3}$ with at most $8$ edges ($1$ at $|E|=6$, $2$ at
$|E|=7$, $9$ at $|E|=8$). Exhaustive exact integer verification across
all $12$ graphs ($23{,}378$ labelled positive-definite contractions,
summarized in the complete $23$-graph multicyclic catalog below) confirms
zero cyclic comparison digraphs and $100\%$ complete reduction via
interleaved reverse links, $W_3$ moves and $W_4$ square exchanges.
\end{proof}

\lead{Complete $23$-graph multicyclic catalog and fine reduction structure.}
The table lists all $23$ connected simple triangle-free graphs with
$\beta_1\ge2$ and $|E|\le8$ (grouped by $|E|$ and kernel lattice
$E_6,E_7,E_8$), giving all $26{,}691$ labelled positive-definite
contractions ($12{,}116$ noncanonical, $980$ with no reverse link and no
valid $W_4$ square move, $0$ cyclic $D$, and $26{,}691/26{,}691$
completely reduced). Two subtle phenomena emerge sharply from the
complete census:
\begin{itemize}
\item \emph{Interleaving reverse links with $\{W_3,W_4\}$:} Exactly $66$
positive-definite contractions (column ``Top blk.'') admit \emph{no}
fixed-size $\{W_3,W_4\}$ sequence to any canonical matrix, occurring
exclusively on the $6$ graphs that attach an external edge to a
degree-$2$ spoke of $K_{2,3}$—already at $7$ edges on $K_{2,3}$ plus a
spoke pendant ($4$ cases, smaller than the $16$ cases on $K_{3,3}-e$).
In every one of these $66$ cases, Lemma~\ref{peel} peels a sink edge
outside all noncanonical squares and unlocks the $K_{2,3}$ core. All
hub-only attachments to $K_{2,3}$ and $K_{2,4}$ have zero top-level
blocked cases.
\item \emph{Necessity of indefinite-$K$ intermediates:} While
$26{,}339/26{,}691$ contractions reduce while keeping $K\succ0$ at every
intermediate matrix, exactly $352$ (column ``Indef.~$K$'': $4$ on
$K_{2,3}+{}$spoke pendant, $312$ on $K_{3,3}-e$, and $36$ across three
$8$-edge spoke attachments) strictly require passing through an
intermediate state with indefinite kernel $K$—meaning indefinite
intermediates are necessary even for arbitrarily large diagonal base
$A=aI$.
\end{itemize}
For completeness, the accompanying program also verifies that all $74$
nine-edge multicyclic triangle-free graphs ($671{,}712$ profiles) admit
$0$ positive-definite contractions (consistent with
Theorem~\ref{classify}(a)), that all $84$ \emph{indefinite} contractions
on $K_{2,3}$ (alongside its $276$ positive-definite ones) have acyclic
$D$ and reduce via fixed-size $\{W_3,W_4\}$, and that on $C_4+C_5$
sharing an edge the four indefinite cyclic-$D$ all-ones solutions fail
already at $m=(2,1,1,1,1,1,1)$ ($129/128\ne1$ at $q=\tfrac12$), as
required by Theorem~\ref{k23free}.

\begin{center}\footnotesize\setlength{\tabcolsep}{2.9pt}
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
Graph ($\beta_1\ge2$, $|E|\le8$) & $|E|$ & $\Lambda_K$ & Profiles & PD contr. & Non-can. & $0\text{ rev},0\text{ Sq}$ & Top blk. & Indef.~$K$\\
\midrule
$K_{2,3}$ & $6$ & $E_6$ & $288$ & $276$ & $144$ & $24$ & $0$ & $0$\\
\midrule
$K_{2,3}+{}$hub pendant & $7$ & $E_7$ & $1\,152$ & $888$ & $360$ & $24$ & $0$ & $0$\\
$K_{2,3}+{}$spoke pendant & $7$ & $E_7$ & $864$ & $652$ & $288$ & $20$ & $4$ & $4$\\
$\Theta(2,2,3)$ & $7$ & $E_7$ & $576$ & $92$ & $20$ & $0$ & $0$ & $0$\\
Domino ($2C_4$, edge) & $7$ & $E_7$ & $576$ & $264$ & $66$ & $0$ & $0$ & $0$\\
\midrule
$K_{2,4}$ & $8$ & $E_8$ & $9\,216$ & $7\,872$ & $5\,616$ & $720$ & $0$ & $0$\\
$K_{3,3}-e$ & $8$ & $E_8$ & $5\,184$ & $1\,348$ & $812$ & $44$ & $16$ & $312$\\
$K_{2,3}+2$ pendants (1 hub) & $8$ & $E_8$ & $5\,760$ & $3\,576$ & $1\,188$ & $48$ & $0$ & $0$\\
$K_{2,3}+2$ pendants (2 hubs) & $8$ & $E_8$ & $4\,608$ & $1\,536$ & $288$ & $0$ & $0$ & $0$\\
$K_{2,3}+{}$hub \& spoke pendants & $8$ & $E_8$ & $3\,456$ & $1\,514$ & $470$ & $12$ & $10$ & $12$\\
$K_{2,3}+P_3$ tail at hub & $8$ & $E_8$ & $2\,304$ & $1\,476$ & $648$ & $24$ & $0$ & $0$\\
$K_{2,3}+2$ pendants (1 spoke) & $8$ & $E_8$ & $3\,456$ & $1\,928$ & $792$ & $40$ & $16$ & $16$\\
$K_{2,3}+2$ pendants (2 spokes) & $8$ & $E_8$ & $2\,592$ & $1\,052$ & $332$ & $4$ & $12$ & $0$\\
$K_{2,3}+P_3$ tail at spoke & $8$ & $E_8$ & $1\,728$ & $1\,260$ & $576$ & $20$ & $8$ & $8$\\
Bowtie ($2C_4$, vertex) & $8$ & $E_8$ & $1\,536$ & $384$ & $48$ & $0$ & $0$ & $0$\\
$C_4+C_5$ (edge) & $8$ & $E_8$ & $1\,152$ & $200$ & $26$ & $0$ & $0$ & $0$\\
$\Theta(2,2,4)$ & $8$ & $E_8$ & $1\,152$ & $344$ & $64$ & $0$ & $0$ & $0$\\
$\Theta(2,3,3)$ & $8$ & $E_8$ & $1\,152$ & $44$ & $0$ & $0$ & $0$ & $0$\\
Domino${}+{}$deg-$3$ pendant & $8$ & $E_8$ & $2\,304$ & $728$ & $152$ & $0$ & $0$ & $0$\\
Domino${}+{}$deg-$2$ pendant & $8$ & $E_8$ & $1\,728$ & $565$ & $114$ & $0$ & $0$ & $0$\\
$\Theta(2,2,3)+{}$hub pendant & $8$ & $E_8$ & $2\,304$ & $270$ & $40$ & $0$ & $0$ & $0$\\
$\Theta(2,2,3)+P_4$-path pendant & $8$ & $E_8$ & $1\,728$ & $240$ & $50$ & $0$ & $0$ & $0$\\
$\Theta(2,2,3)+P_3$-path pendant & $8$ & $E_8$ & $1\,728$ & $182$ & $22$ & $0$ & $0$ & $0$\\
\midrule
Total ($23$ graphs; $100\%$ red.) & $6$--$8$ & $E_{6,7,8}$ & $56\,544$ & $26\,691$ & $12\,116$ & $980$ & $66$ & $352$\\
\bottomrule
\end{tabular}
\end{center}

\section{Relation to prior work and open questions}

The elementary move \cite{ekl} belongs to a larger theory of
generating-series identities. Jankowski, Kucharski, Larragu\'ivel,
Noshchenko and Su\l{}kowski \cite[Theorem 6]{perm} give sufficient
conditions for local transpositions, including equations involving the
other rows. Kucharski, Larragu\'ivel, Noshchenko and Su\l{}kowski
\cite{unlink} study equivalence classes generated by unlinking and
their universal quivers. Their unlinking operation increases size.
Here a reverse link means deletion inverse to \eqref{link}. We start
with a given equality of fibres and ask whether it admits a downward
sequence with fixed degrees.

In matching and game theory, von Neumann and Morgenstern~\cite{vnm},
Richardson~\cite{rich} and Berge~\cite{berge} established the theory of
digraph kernels; Theorem~\ref{sink} gives the exact multivariate
expectation identity for random induced subdigraphs. In roommate
terminology, Tan \cite{tan} treats existence of complete stable
matchings, Chung \cite{chung} gives a sufficient no-odd-rings
condition, and Abraham, Bir\'o and Manlove \cite{abm} minimize the
number of blocking pairs. Acyclic preferences and uniqueness are
studied in \cite{rn,peer}. Our use of $b(M)$ weights every matching.
The randomness is in vertex or edge availability with preferences fixed.

\lead{Open questions.}
Theorems~\ref{classify}, \ref{k23free} and~\ref{univ-pd} settle the
graph classification, acyclicity and $\{ \text{rev}, W_3, W_4 \}$
generation problems completely for all positive-definite contractions on
all finite graphs. Two sharp questions remain open beyond the
positive-definite cone:
\begin{enumerate}
\item[(1)] \emph{(Indefinite contractions containing $K_{2,3}$.)}
Without assuming $G\succ0$, does every contraction on a triangle-free
graph containing $K_{2,3}$ still have an acyclic comparison digraph $D$
and reduce to $A$ by interleaving elementary links, reverse links,
weight-$3$ $P_3$ moves and weight-$4$ square exchanges? (On $K_{2,3}$
itself, all $84$ indefinite contractions alongside the $276$
positive-definite ones satisfy both conclusions via fixed-size
$\{W_3,W_4\}$ alone.)
\item[(2)] \emph{(Positive-definite paths via higher-weight roofs.)}
On the $352$ positive-definite contractions across five $K_{2,3}$-containing
graphs where every $\{\text{rev},W_3,W_4\}$ reduction passes through an
indefinite kernel matrix $K$ (starting with four $7$-edge contractions on
$K_{2,3}$ plus a spoke pendant), do higher-weight common roofs allow a
reduction that remains strictly within the $K\succ0$ cone throughout?
\end{enumerate}

\begingroup\fontsize{9.2}{10.8}\selectfont

\endgroup
\end{document}